\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\co}[1]{\overline{#1}}
\newcommand{\rev}{^{\mathrm r}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\begin{document}
\title{Two conjectures of Shen on orbits related to the Kolakoski sequence}
\hypersetup{pdftitle={Two conjectures of Shen on orbits related to the Kolakoski sequence},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 26 December 2026}
\maketitle
\begin{abstract}
Shen studied a family of permutations of the finite sequences over two letters $m$ and $n$ that describe how the Kolakoski sequence and its generalizations change when a sequence is read as run lengths. He proved an upper bound for the lengths of the orbits, and he conjectured for $m=1$ and for $m=-1$, with $n$ even, that the orbits of certain explicit sequences attain this bound. MacAulay proved recently for positive letters that orbits of this length exist, but not that they contain the sequences of the conjecture. We prove both conjectures. The proof is a short induction, in which a palindrome structure is preserved. It also gives the result for a larger family of permutations. The results are formalized in Lean~4.
\end{abstract}

\section{Introduction}
Let $m\ne n$ be two integers, which we call \emph{letters}, and let $\co m=n$ and $\co n=m$. If $m,n>0$, then a sequence $s$ of positive integers and a letter $x$ define a sequence over $\{m,n\}$: the lengths of its runs are the terms of $s$, and its first letter is $x$. The Kolakoski sequence \cite{ko} is the fixed point of this operation for the letters $1$ and $2$ and the first letter $1$. Shen \cite{sh} repeats the operation. For $s$ and $t=t_1t_2\cdots t_k\in\{m,n\}^k$ let $s_0=s$, and let $s_i$ be the sequence with the run lengths $s_{i-1}$ and the first letter $t_i$. The \emph{torsion} $C_{m,n}(s,t)\in\{m,n\}^k$ is the sequence whose $i$th term is the letter different from the last term of $s_i$. For two finite sequences $s,s'$ we have \cite[Proposition~2.4]{sh}
\begin{equation}\label{eq:conc}
C_{m,n}(ss',t)=C_{m,n}\bigl(s',C_{m,n}(s,t)\bigr).
\end{equation}
Every map $C_{m,n}(s,-)$ is a permutation of $\{m,n\}^k$, and Shen proved that its orbits have at most $2^{\lceil k/2\rceil}$ elements \cite[Proposition~3.3]{sh}. He also defined $C_{m,n}(s,t)$ for arbitrary integers $m\ne n$ and arbitrary sequences $s$ of integers \cite[Definition~3.6]{sh}. For one term $s=c$ the definition is
\begin{equation}\label{eq:def}
C_{m,n}(c,xt)=\co x\;C_{m,n}(x,-)^{c}(t)\qquad(x\in\{m,n\}),
\end{equation}
where the exponent $c$ means the power of a permutation, and for longer sequences $s$ it is \eqref{eq:conc}. For positive integers both definitions agree. Shen stated two conjectures, in which exponents of sequences mean repetition.

\begin{theorem}[{\cite[Conjecture~3.4]{sh}}]\label{thm:a}
Let $n$ be even and $j>0$. Then the orbit of $1^{2j-1}$ under $C_{1,n}(1,-)$ has length $2^j$.
\end{theorem}

\begin{theorem}[{\cite[Conjecture~3.7]{sh}}]\label{thm:b}
Let $n$ be even, possibly nonpositive, let $j>0$, and let $v=(n,-1)$. Then the orbits of $(-1)\,v^{j-1}$ and of $v^{j-1}\,n$ under $C_{-1,n}(-1,-)$ have length $2^j$.
\end{theorem}

So the upper bound of Shen is attained in both cases. By \cite[Proposition~3.5]{sh}, Theorem~\ref{thm:a} for $n>0$ is equivalent to the following statement: if we start with the sequence $1^{2^j}$ and repeat the operation above $2j$ times, always with the first letter $1$, then we obtain a sequence of odd length. Shen verified both conjectures for $j\le13$.

MacAulay \cite{ma} studied the group that is generated by the maps $C_{m,n}(s,-)$ for positive letters. For letters of different parity and odd $k\ge3$ he proved that $C_{m,n}(s,-)$ has exactly two orbits of length $2^{\lceil k/2\rceil}$ if the number of terms of $s$ and their sum are both odd, and no orbit of this length otherwise \cite[Theorem~3]{ma}. For $s=1$ this gives an orbit of the length in Theorem~\ref{thm:a}, and MacAulay remarks that his proof does not show that it contains $1^{2j-1}$. A formalization of his paper \cite{fp} lists Theorem~\ref{thm:a} as an open conjecture.

We prove both theorems by one induction. For this we need more general sequences $s$. A \emph{palindrome} is a sequence that is equal to its reverse.

\begin{theorem}\label{thm:main}
Let $m\in\{1,-1\}$, and let $n$ be even. Let $y=m$ if $m=1$, and $y=n$ if $m=-1$. Let $q$ be a palindrome of integers of even length. Then for every $j>0$ the orbit of
\[
t_j=(m\,y)^{j-1}\,m
\]
under $C_{m,n}(mq,-)$ has length $2^j$.
\end{theorem}

If $q$ is empty and $m=1$, then this is Theorem~\ref{thm:a}. If $q$ is empty and $m=-1$, then it is the first half of Theorem~\ref{thm:b}. The second half follows since the two sequences are in the same orbit (Lemma~\ref{lem:image}).

The condition that $q$ is a palindrome is not necessary, but it cannot be omitted. Let $m=1$, $n=2$, and $s=(1,1,2,1,2)$. The number of terms and their sum are odd, so there are orbits of length $8$ on $\{1,2\}^5$ by \cite[Theorem~3]{ma}. But the orbit of $1^5$ under $C_{1,2}(s,-)$ has length~$4$.

\section{Words}
From now on $n$ is even, and $m$ is $1$ or $-1$. We write $c\cdot t$ for $C_{m,n}(c,t)$ and $c^{-1}\cdot t$ for the image of $t$ under the inverse map. A \emph{word} is a finite sequence $w=c_1^{e_1}c_2^{e_2}\cdots c_r^{e_r}$ of integers with exponents $e_i\in\{1,-1\}$. It acts on the sequences over $\{m,n\}$ from left to right: first $c_1^{e_1}$, then $c_2^{e_2}$, and so on. By \eqref{eq:conc}, a word without negative exponents acts as $C_{m,n}(w,-)$. We do not cancel $c\,c^{-1}$ in words. Let $|w|=r$, and let $w\rev=c_r^{e_r}\cdots c_1^{e_1}$. For a letter $x$ and an integer $c$, $x^c$ is the word that consists of $c$ copies of $x^{1}$ if $c>0$ and of $|c|$ copies of $x^{-1}$ if $c<0$, and $x^0$ is the empty word. These exponents are formal: for $x=c=-1$ the word $x^c$ is one letter $-1$ that acts by the inverse map.

By \eqref{eq:def} we have
\[
c\cdot xt=\co x\,(x^{c}\cdot t),\qquad c^{-1}\cdot xt=\co x\,(\co x^{\,-c}\cdot t).
\]
So a word $w$ changes the first term $|w|$ times, and
\begin{equation}\label{eq:act}
w\cdot xt=x'\,\bigl(S_x(w)\cdot t\bigr),\qquad x'=\begin{cases}x&\text{if $|w|$ is even,}\\ \co x&\text{if $|w|$ is odd,}\end{cases}
\end{equation}
where $S_x(w)$ is the concatenation of the words $x_i^{c_i}$ (if $e_i=1$) or $\co{x_i}^{\,-c_i}$ (if $e_i=-1$) for $i=1,\dots,r$, with $x_i=x$ for odd $i$ and $x_i=\co x$ for even $i$.

\begin{lemma}\label{lem:S}
Let $u,w$ be words, and let $x$ be a letter.
\begin{enumerate}
\item[(a)] $S_x(uw)=S_x(u)\,S_{x'}(w)$, where $x'=x$ if $|u|$ is even and $x'=\co x$ if $|u|$ is odd.
\item[(b)] $S_x(w\rev)=S_{x'}(w)\rev$, where $x'=x$ if $|w|$ is odd and $x'=\co x$ if $|w|$ is even.
\item[(c)] $|S_x(w)|$ is congruent modulo $2$ to the number of odd integers $c_i$ in $w$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) and (c) are clear from the definition. For (b), the factor that belongs to $c_i^{e_i}$ depends only on $c_i$, $e_i$, and $x_i$, and it is a palindrome. The position of $c_i^{e_i}$ in $w\rev$ is $r+1-i$. It has the same parity as $i$ if and only if $r$ is odd.
\end{proof}

\begin{lemma}\label{lem:step}
Let $q$ be a palindrome of even length, where $q$ is a word. Then there is a word $q'$ that is also a palindrome of even length, such that for all $t$
\[
(mq\,mq)\cdot m\,y\,t=m\,y\,\bigl((mq')\cdot t\bigr).
\]
\end{lemma}
\begin{proof}
Let $p=S_n(q)$. Since $|q|$ is even, $S_m(q)=S_m(q\rev)=p\rev$ by Lemma~\ref{lem:S}(b). Since $|mq|$ is odd, Lemma~\ref{lem:S}(a) gives
\[
S_m(mq\,mq)=S_m(m)\,S_n(q)\,S_n(m)\,S_m(q)=m^m\,W,\qquad W=p\;n^m\,p\rev .
\]
Here $m^m$ and $n^m$ are words of length $1$, because $m=\pm1$. So $W$ is a palindrome of odd length. By \eqref{eq:act} the first term $m$ is fixed, and $m^mW$ acts on $y\,t$. Its length is even, so $y$ is also fixed, and $S_y(m^mW)$ acts on $t$. We have
\[
S_y(m^m)=m .
\]
Indeed, if $m=1$, then $y=m$ and $S_m(m)=m^1$. If $m=-1$, then $y=n$ and $S_n(m^{-1})=\co n^{\,-m}=m^1$. Hence $S_y(m^mW)=m\,q'$ with $q'=S_{\co y}(W)$. By Lemma~\ref{lem:S}(b), $q'$ is a palindrome since $|W|$ is odd. All integers in $W$ are letters. The odd ones are the letters $m$ in $p$ and $p\rev$, and their number is even since $n$ is even. So $|q'|$ is even by Lemma~\ref{lem:S}(c).
\end{proof}

\section{Proofs of the theorems}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
We show by induction on $j$ that the claim is true for all words $q$ that are palindromes of even length. For $j=1$ we have $t_1=m$, and $mq$ exchanges the sequences $m$ and $n$ of length one, because its length is odd.

Let the claim be true for $j$. We have $t_{j+1}=m\,y\,t_j$. The word $mq$ changes the first term of every sequence. So the length of the orbit of $t_{j+1}$ is even, and it is twice the length $L$ of the orbit under $mq\,mq$. By Lemma~\ref{lem:step} the map of $mq\,mq$ sends $m\,y\,t$ to $m\,y\,(mq'\cdot t)$ for all $t$. So $L$ is the length of the orbit of $t_j$ under $mq'$, which is $2^j$ by the induction hypothesis.
\end{proof}

\begin{lemma}\label{lem:image}
For $m=-1$ and $j>0$ we have $C_{-1,n}\bigl(-1,\,(-1)\,v^{j-1}\bigr)=v^{j-1}\,n$.
\end{lemma}
\begin{proof}
For $j=1$ both sides are $n$. Let $j\ge2$ and $t=(-1)\,v^{j-2}$, so that $(-1)\,v^{j-1}=m\,n\,t$. Then
\[
m\cdot m\,n\,t=n\,(m^{-1}\cdot n\,t)=n\,m\,(m\cdot t),
\]
and $n\,m=v$. The claim follows by induction.
\end{proof}

Theorems~\ref{thm:a} and~\ref{thm:b} are now proved. We note a consequence for sequences of even length.

\begin{corollary}
The bound $2^{\lceil k/2\rceil}$ in \cite[Proposition~3.3]{sh} is attained for every $k>0$, for the letters $1$ and $n$ with $n>0$ even and for $s=1$.
\end{corollary}
\begin{proof}
For odd $k$ this is Theorem~\ref{thm:a}. If $k=2j$, then the first $2j-1$ terms of $1^{2j}$ already have an orbit of length $2^j$. The first $i$ terms of $C_{m,n}(s,t)$ depend only on the first $i$ terms of $t$, so the orbit of $1^{2j}$ has at least $2^j$ elements.
\end{proof}

\begin{remark}
Shen writes in \cite[Section~4]{sh} that $C_{m,n}(0,-)$ is the identity if $n=0$. With \eqref{eq:def} this map changes the first term and fixes the others. We use \eqref{eq:def}. If $0$ acted as the identity, then for $n=0$ the orbit of $1^k$ under $C_{1,0}(1,-)$ would have length $2^k$ instead of $2^{\lceil k/2\rceil}$.
\end{remark}

\section{Formalization and checks}
\begin{sloppypar}
Theorems~\ref{thm:a}, \ref{thm:b}, and~\ref{thm:main} are formalized in Lean~4 \cite{lean} with Mathlib \cite{mathlib}. The files are in the repository
\end{sloppypar}
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}
\end{center}
\begin{sloppypar}\noindent
(commit \texttt{92279bbcc1dc36a756fc8fc95ad6dd7303cd3cff}). The letters $m$ and $n$ are \texttt{true} and \texttt{false}, and \texttt{V} or \texttt{v} gives their values. The main definitions and statements are as follows, with some symbols written in ASCII.
\end{sloppypar}
{\small
\begin{verbatim}
def runs : Bool -> List Nat -> List Bool
  | _, [] => []
  | x, r :: s => List.replicate r x ++ runs (!x) s

def C (v : Bool -> Nat) : List Nat -> List Bool -> List Bool
  | _, [] => []
  | s, x :: t => (!((runs x s).getLastD x)) :: C v ((runs x s).map v) t

theorem shen_conjecture_3_4 (n : Nat) (hn : Even n) (h0 : 0 < n)
    (j : Nat) (hj : 0 < j) :
    minimalPeriod (C (fun b => if b then 1 else n) [1])
      (List.replicate (2 * j - 1) true) = 2 ^ j

theorem shen_conjecture_3_4_int (n : Int) (hn : Even n)
    (j : Nat) (hj : 0 < j) :
    minimalPeriod (act (fun b => if b then 1 else n) (2 * j - 1) 1)
      (List.replicate (2 * j - 1) true) = 2 ^ j

theorem shen_conjecture_3_7 (n : Int) (hn : Even n)
    (j : Nat) (hj : 0 < j) :
    minimalPeriod (act (W n) (2 * j - 1) (-1))
      (true :: vpow (j - 1)) = 2 ^ j /\
    minimalPeriod (act (W n) (2 * j - 1) (-1))
      (vpow (j - 1) ++ [false]) = 2 ^ j

theorem period_ev (hm : V true = 1 \/ V true = -1)
    (hn : Even (V false)) (j : Nat) (q : Word)
    (hq : q.reverse = q) (hl : Even q.length) :
    minimalPeriod (ev V (2 * j + 1) ((V true, true) :: q))
      (tt (decide (V true = 1)) j) = 2 ^ (j + 1)
\end{verbatim}
}
\begin{sloppypar}
All names are in the namespace \texttt{Kolakoski}. \texttt{C} is the torsion for positive letters. \texttt{act V k c} is the map \eqref{eq:def} on sequences of length at most $k$, as a permutation of the finite sequences that changes only the first $k$ terms. \texttt{W n} gives the letters $-1$ and $n$, and \texttt{vpow i} is $v^i$. In \texttt{period\_ev}, a word is a list of pairs of an integer and a sign (\texttt{true} for the exponent $1$), \texttt{ev V k w} is the action of the word \texttt{w}, and \texttt{tt} is the sequence $t_{j+1}$ of Theorem~\ref{thm:main}. The theorem \texttt{shen\_general} is the case $m=1$, $n>0$ for a palindrome $q$ over $\{1,n\}$, with the definition \texttt{C}. The statements in the introduction about \cite[Proposition~3.5]{sh}, the example $s=(1,1,2,1,2)$, the corollary, and the remark are not formalized.
\end{sloppypar}

{\raggedright The files are \path{Proofs/KoOrbit.lean} and \path{Proofs/KoShen.lean}. The file \path{Proofs/Check/KoShen.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.\par}

The script \path{scripts/kolakoski/orbit.py} in the repository calculates the orbits directly from the definitions in \cite{sh} for small $n$ and $j$, and it agrees with the theorems. We searched for earlier proofs on 26 December 2026 (arXiv, Semantic Scholar, Zenodo, DataCite, and GitHub) and found none.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic; Version~1 was reviewed with Gemini, Google) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.


\begin{thebibliography}{99}\raggedright
\bibitem{fp} Google DeepMind, \emph{formal-papers-2026}, \path{arxiv/2605.14234}, 2026. \url{https://github.com/google-deepmind/formal-papers-2026}.
\bibitem{ko} W.~Kolakoski, \emph{Self generating runs, Problem 5304}, Amer.\ Math.\ Monthly \textbf{72} (1965), 674.
\bibitem{lean} L.~de~Moura and S.~Ullrich, \emph{The Lean 4 theorem prover and programming language}, in \emph{Automated Deduction, CADE 28}, Lecture Notes in Comput.\ Sci., vol.~12699, Springer, 2021, pp.~625--635. \url{https://doi.org/10.1007/978-3-030-79876-5_37}.
\bibitem{ma} N.~MacAulay, \emph{Group theory of the Kolakoski sequence}, 2026. \href{https://arxiv.org/abs/2605.14234}{arXiv:2605.14234}.
\bibitem{mathlib} The mathlib community, \emph{The Lean mathematical library}, in \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020)}, ACM, 2020, pp.~367--381. \url{https://doi.org/10.1145/3372885.3373824}; \href{https://arxiv.org/abs/1910.09336}{arXiv:1910.09336}.
\bibitem{sh} B.~Shen, \emph{The Kolakoski sequence and related conjectures about orbits}, Exp.\ Math.\ \textbf{29} (2020), no.~1, 54--65. \url{https://doi.org/10.1080/10586458.2018.1434703}; \href{https://arxiv.org/abs/1702.08156}{arXiv:1702.08156}. We use the numbering of the arXiv version.
\end{thebibliography}
\end{document}